\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,hmargin=27mm,vmargin=27mm]{geometry}
\usepackage{microtype,graphicx,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\sg}{sg}
\newcommand{\eps}{\varepsilon}
\newcommand{\dP}{d_{\!P}}

\renewenvironment{abstract}
  {\begin{quotation}\small\noindent\textsc{Abstract.}\enspace\ignorespaces}
  {\end{quotation}}
\title[\protect\scalebox{0.84}{Every Legendrian link in every contact three-manifold has support genus at most one}]{Every Legendrian link in every contact three-manifold has support genus at most one}
\author{Eric Stenhede}
\date{}
\hypersetup{pdftitle={Every Legendrian link in every contact three-manifold has support genus at most one},
  pdfauthor={Eric Stenhede},pdfsubject={Condensed proof for mathematical review}}

\begin{document}
\maketitle

\section*{Preface}
Giroux's correspondence \cite{Gir02} identifies positive cooriented
contact structures on a closed oriented three-manifold, up to isotopy,
with open books, up to isotopy and positive stabilization. Since Giroux’s work, one of the main themes in three-dimensional contact topology has been to better understand this correspondence. For example, given that many different open books can support the same contact structure, one very natural question is how small we can make the genus of their pages.

In 2004, Etnyre \cite{Etn04} proved that every overtwisted contact
structure is supported by a planar open book, and he used symplectic
fillings to give examples of tight contact structures for which genus
zero is impossible.\footnote{Etnyre also pointed out that genus one
might still suffice for every contact structure.} Etnyre and Ozbagci later introduced the term support genus for the smallest genus of an open book supporting a given contact structure and gave an example with support genus exactly one.

Whether there is a contact structure of support genus greater than
one has been one of the central open questions in three-dimensional
contact topology for more than two decades. In the Kirby problem list, Baldwin asks both
whether such a contact structure exists and whether the support genus
can be arbitrarily large \cite[Problem~3.45(a),(b)]{BKR26}.

I asked ChatGPT to work on this problem, and the argument it came up with would, if correct, answer both of Baldwin’s questions in the negative. In fact, Theorem A goes quite a bit further, since we can prescribe a Legendrian link in advance and still find a genus-one open book supporting the given contact structure with the whole link on a single page.

The rest of this manuscript was generated entirely by AI, but I want to take the time to digest the argument and then write it up by hand in a more human-friendly way. I think that a result of this importance deserves a careful exposition, and I would like to make the proof as accessible as possible.

I have also discussed the problem with John Baldwin, who told me that he too had recently obtained the bound in Theorem~\ref{thm:contact}, and we may end up writing the paper together.

\vfill
\noindent\textbf{Acknowledgements.}
This research was funded by the Austrian Science Fund
(FWF) [\href{https://doi.org/10.55776/PAT7436924}{10.55776/PAT7436924}]. For open access purposes, the author has applied a CC BY public copyright license to any author accepted manuscript version arising from this submission.

I also thank OpenAI for providing access to ChatGPT through the
\emph{ChatGPT for Academic Researchers} program.

\clearpage
\begin{abstract}
We give a short account of a proposed proof that every Legendrian link
in a closed connected cooriented contact three-manifold lies on a single page
of a genus-one open book supporting the given contact structure.
In particular, every such contact structure has support genus at most one.
\end{abstract}

\section{Introduction}

Let $(Y,\xi)$ be a closed connected cooriented contact three-manifold.
An open book on $Y$ \emph{supports} $\xi$ if $\xi$ admits a contact
form $\alpha$ which is positive on the binding and for which $d\alpha$
is a positive area form on the interior of each page. We call such
a form \emph{compatible} with the open book. The \emph{support genus}
$\sg(\xi)$ of $\xi$ is the smallest genus of a page of an open book
supporting $\xi$ \cite{EO08}.

\begin{theorem}\label{thm:link}
Let $(Y,\xi)$ be a closed connected cooriented contact three-manifold
and let $L\subset(Y,\xi)$ be a Legendrian link. Then $L$ is contained
in the interior of a single page of a genus-one open book supporting
$\xi$.
\end{theorem}

\begin{theorem}\label{thm:contact}
Let $Y$ be a closed connected oriented three-manifold. Every positive
cooriented contact structure $\xi$ on $Y$ satisfies $\sg(\xi)\leq1$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:contact}]
This is the special case of Theorem~\ref{thm:link} in which $L$ is empty.
\end{proof}

\section*{Proof of Theorem~\ref{thm:link}}

We will use two open books with angles $\theta$ and $t$. The first
one has genus one. By replacing solid tori about Legendrian knots
on its pages we will obtain the second one, whose monodromy we can
prescribe up to positive stabilization. The angle $t$ determines
the order of the Dehn twists. We will see that we can vary $\theta$
while keeping $t$ fixed. This is what allows us to put the components
of the link on different pages of the second open book and on the
same page of the first.

By the surgery theorem of Ding and Geiges and the cancellation
lemma \cite{DG04}, \cite[Lemma~2.1]{EKO23}, contact surgeries on some
Legendrian link $J\subset Y$ recover the standard contact three-sphere.
Move $J$ off $L$ by a small contact isotopy and put $K=L\cup J$.
Every solid torus in $Y$ disjoint from $K$ is tight, since an
overtwisted disk in it would survive the surgeries.

\medskip
\noindent\emph{The monodromy we want to realize.}
By Giroux's construction using a contact cell decomposition, there
is an open book supporting $\xi$ with $K$ on one page
\cite[Corollary~4.23]{Etn06}.
By positive stabilizations arrange that the page has genus $h\geq2$
and connected boundary. Cutting the page along $K$ leaves it
connected, since by Stokes' theorem every component of the cut
surface meets the binding.

Here and below we can stabilize away from the page containing $K$,
even if the stabilizing arc meets the projection of $K$. Indeed, take small neighborhoods
of the endpoints over all angles, joined by a strip about the rest
of the arc over a small interval of unused angles. Their union,
after collapsing the circles over the boundary, is a ball missing $K$.
In the Thurston--Winkelnkemper construction \cite{TW75} one can use
the primitive $x\,dy-y\,dx$ near the arc, as near a diameter of the
disk. Since the integral along the diameter is zero and each cut piece
meets the boundary, we can extend the primitive with positive
derivative by prescribing the total area of each piece. The two balls before and after
plumbing are therefore the ones in the disk open book and its
positive Hopf stabilization. Both are tight and agree on a collar,
so relative uniqueness on the ball applies \cite{Eli}.

Write $\tau_b$ for a positive Dehn twist about $b$ and $\delta$
for the boundary twist. We can multiply the monodromy on the left
by a nonempty positive word to obtain a power of $\delta$. Indeed,
nonseparating twists generate the mapping class group, and the chain
relation $(\tau_{b_1}\cdots\tau_{b_{2h}})^{4h+2}=\delta$ can start
with any such twist \cite{FM}. Thus each inverse twist is a positive
word times the central element $\delta^{-1}$. Realize each letter by a positive
stabilization along an arc going from the boundary to the curve,
once around it and back. Capping the small boundary component just
created recovers the desired twist. Thus we obtain a monodromy
$\varphi$ which becomes a power of $\delta$ on capping the new
boundary components, numbered $0,\ldots,r$. We use the convention
that the rightmost map acts first. The complement of $K$
in the page is still connected.

\medskip
\noindent\emph{The genus-one open book.}
Identify opposite sides of a regular $4G$-gon by translations, where
$G$ will be chosen large. Denote the center by $q$, the common
vertex by $p$ and put $D=2G-2$. Over the complement of $p$ take the
product with a circle of coordinate $t$. Map it to the bundle of
cooriented lines by the ray of the covector
\[
  \eta=\operatorname{Re}\big(e^{iDt}(dx+i\,dy)\big),\qquad
  u(t)=(\cos Dt,-\sin Dt),\qquad t\in\mathbb R/2\pi\mathbb Z .
\]
Here $u(t)$ is the unit normal defining the coorientation. At $p$,
where $dx+i\,dy=d(z^{D+1})$, take $\vartheta=t+\arg z$ as fiber
coordinate. The ray is then that of
$\operatorname{Re}(e^{iD\vartheta}dz)$. This gives a fiberwise
$D$-fold cover $V$ with the pullback contact structure.

A diameter joins opposite side midpoints. Each time $t_0$ at which
$u(t_0)$ is normal to a diameter will be called a \emph{passage}.
Lift the parallel at signed distance $a$ in this normal direction to
time $t_0$ and denote it by $C(t_0,a)$. It is Legendrian, as is
$Q(a)=\{(q+a u(t),t)\}$. The key point is that for all small $|a|$
these knots lie on the page
\[
                         \theta=\pi+c a
\]
of a single genus-one open book, for some $c>0$. The fiber over $p$
lies on the page $\theta=0$.

To see this, adapt Massot's construction \cite{Mas12}. Join adjacent
side midpoints as in \cite[Figure~9]{DO24}. The resulting $2G$
circles form the zero level of a Morse function $l$ with minimum
$q$, maximum $p$ and $2G$ saddles at their crossings. Take an
increasing vector field $X$ equal to $\nabla l$ near this level,
radial at $q$ and negative radial at $p$. In each diameter strip
prescribe its normal component to be the signed normal coordinate
$x$. This agrees at the saddles with $l=(x^2-\nu y^2)/2$,
$\nu>0$. Complete the two complementary disks by nested level
circles transverse to the radii from $q$ to the saddles in the
central disk. The fields on the strips then extend by convex
interpolation.

On the unit cotangent bundle put $\kappa(v)=v(X)$, $b=R\kappa$,
where $R$ is the tautological Reeb field, and $F=l-\eps b$.
Use the flat metric along the strips and the zero level, and the
Euclidean metric in $z$ near $p$. In the linear critical charts
$X(x)=Ax$, with $A$ symmetric, the contact lift $\widehat X$
satisfies
\[
 b=v^tAv,\qquad \widehat X F=Xl+2\eps|Av-bv|^2 .
\]
Thus for small $\eps>0$, $\widehat X F\geq0$ everywhere and $Fb<0$
at its zeros. For large $N$, $H=\sinh(NF)$ satisfies
$\widehat X H-Hb>0$. By \cite[Proposition~3.2(c)]{Gironella},
$\arg(H-i\kappa)$ gives a supporting open book.

Over each straight segment the binding consists of the two tangent
covectors. At a saddle, on $\kappa=0$ write
$(x,y)=w(v_y,v_x/\nu)$. Then $F=-(w^2/(2\nu)+\eps)b$, so these
lifts continue straight through the crossing. Each evaluates with
constant sign on the oriented tangent and hence has zero winding.
Upstairs there are $4GD$ binding components. The double of a page,
$\{\kappa=0\}$ lifted to $V$, covers the complement of the critical
disks with degree $2D$ and has annuli over the disks. Its Euler
characteristic is $2D(2-2G-(2G+2))=-8GD$. The pages are connected
since a binding meridian has degree one. A page thus has Euler
characteristic $-4GD$ and $4GD$ boundary components, so its genus
is one.

Along the normal lifts of the diameters and over $q$ we have
$\kappa=0$, $b=1$ and $H<0$. There $\kappa$ increases along the Reeb
field of a compatible form. We can thus replace the angle near these
curves by $\pi+c\kappa$, interpolating with a cutoff decreasing in
the distance from $\pi$ and taking $c$ small. The new angle is closer to $\pi$ in the
transition region, so the cutoff contributes a nonnegative derivative
along this Reeb field. By the choice of $X$ we have $\kappa=a$ on
both $C(t_0,a)$ and $Q(a)$, while $H>0$ over $p$.

\goodbreak
\medskip
\noindent\emph{Putting the link on one page.}
We now use $t$ as the angle of the second open book. First take
the polygon of genus $h$. Remove a disk about $p$ and small disks,
parametrized by translation, about the points
\[
             X_j(t)=q+s_j u(t),\qquad 0=s_0<s_1<\cdots<s_r .
\]
At a passage we may insert twists of either sign about parallels
in any gap between the disks or on either side of the entire row. We explain below how to do this in the contact
manifold. One turn will mean a full rotation of $u$.

Before removing the moving disks, the page is a disk with $2h$
bands. Label the diameters $a_1,\ldots,a_{2h}$ in order of passage
in the first half turn. The feet occur in this order twice around
the disk. Set $b_1=a_1$ and obtain $b_i$ by smoothing $a_{i-1}$
and $a_i$ toward consecutive feet. Thus
$b_i=\tau_{a_{i-1}}^{\pm1}(a_i)$. These curves form a filling
chain, since neighbors cross once in their common band and all
other pairs are disjoint. In particular $\delta$ is a word in
diameter twists. The normals in this half turn lie in an open
semicircle. We can therefore move the common intersection slightly
to the negative side of every diameter. Confine the moving disks and
the isotopy transporting them to a still smaller disk about $q$.
Each displaced diameter is now isotopic off this disk to any
sufficiently close negative parallel outside it.

Let $k$ be the number of components of $K$. Identify them with
$b_2,b_4,\ldots,b_{2k}$ by the classification of surfaces. Indeed,
cutting along these curves leaves a connected surface, as the
cocore of band $2i$ is dual to $b_{2i}$. Fix a small $a<0$.
At passage $2i$ mark the parallel at distance $a$ and at passage
$2i-1$ insert a twist $A_{2i-1}$ at a nearby distance. Choose its
sign so that pulling the marked curve back across this twist gives
$b_{2i}$. Earlier twists miss this smoothing. Thus the marked
parallels $K'$ represent the prescribed curves on the initial page
and all lie on $\theta=\pi+ca$. Write $R_0$ for the return due to
the disks alone. The first turn gives $\Phi=R_0A_{2k-1}\cdots A_1$.

\medskip
\noindent\emph{Recovering the monodromy.}
Enlarge the genus to a multiple of $h$ with at least $r$ diameters,
keeping the apothem fixed so the old bands persist. Extend maps by
the identity. We want the intermediate turns to give
$R_0^{-1}\varphi\Phi^{-1}$. On forgetting the moving disks this is
a word in diameter twists, which we can insert one per turn.
How do we recover the motion of the disks?

At a passage, opposite twists on either side of $X_i$ push it once
around its parallel. Indeed, translate the strip containing the
point by one period and taper the translation on both sides.
First make a turn with trivial return. Assign each $i>0$ a different
diameter with unit tangent $e_i$. Push $X_i$ forward when $u\cdot e_i$
changes from positive to negative and backward at the opposite
passage. Unroll the cylinder of this diameter from $q$ to $q$.
The track consists of two inward semicircles joined by horizontal
segments at heights $\pm s_i$. Starting with the largest index,
slide each track longitudinally to the middle of its cylinder, then
contract the transverse segment. In the central disk the longitudinal
displacement from $X_i$ has the sign of $u\cdot e_i$, so the height
$u\cdot(z-q)$ of the sliding point $z$ is at least $s_i$. The remaining
points there have strictly smaller heights, even during their pushes.
Outside the disk the thin cylinders are disjoint. This contracts
the motion, including the translation frames. These pushes only
compute the effect of the twists. The actual disks keep following
the points $X_j(t)$.

Restore the points in order $r,\ldots,0$. By the Birman exact
sequence \cite{FM}, at step $j$ it suffices to realize all pushes
of $X_j$ around loops missing the points already restored. Use the
preceding turn for $i>j$ and push $X_j$ once around any diameter,
in either direction. If two pushes occur at the same passage,
push $X_j$ first. Shrink $s_j$ to zero and repeat the
slides. If a point occupies this diameter, bend the loop around
the midpoint on the side opposite to that point \emph{before}
contracting its transverse segment. At the opposite passage the
same direction of travel gives the other detour. The change of
initial configuration is common to all these loops. The diameters
form a spine, and the two detours at each occupied midpoint give
a spine of the punctured surface. This gives all the required
pushes. For parametrized disks only boundary twists remain, which
we incorporate in the binding coordinates below.

\goodbreak
Finally choose $G$ a sufficiently large multiple of the enlarged
genus so that $D$ turns suffice. Fill spare turns by turns with
trivial return. In the last turn insert one positive twist through
each added band, at a negative distance missing the disk motion.
Writing $C$ for their product gives the return
\[
           (C R_0)(R_0^{-1}\varphi\Phi^{-1})\Phi=C\varphi .
\]
Each twisting curve crosses its own new band once and misses all
other new bands. Thus these are positive stabilizations of the
original open book.

Perform them with $K$ still on the initial page. In the
Thurston--Winkelnkemper construction use a compatible form $c_0\,dt+\lambda$ with $\lambda$ independent
of $t$ throughout the first half turn. Indeed, we can keep the
primitive of the initial page fixed on this interval, interpolate
on the remaining interval and take $c_0$ large. The Reeb flow
then translates each $b_{2i}$ to its marked time. The resulting link is Legendrian
isotopic to $K$. At distinct times only the individual isotopy
classes pulled back to the initial page matter. Indeed, perform
and undo each curve isotopy in its own time interval and isotope
the return maps after the last mark. Transporting the compatible
form to the open book with angle $t$ gives a compatible form $\beta$
for which the marked link $K'$ corresponds to $K$ in $(Y,\xi)$.

\medskip
\noindent\emph{Comparing the contact structures.}
Let $S$ consist of the fiber over $p$, the knots $Q(s_j)$ and one
parallel for each nonzero twist power. Choose all twist distances
distinct and different from $a,s_0,\ldots,s_r$. Thus the components
of $S$ lie on pairwise distinct pages of the genus-one open book,
all different from the one containing $K'$. We realize the second
open book by replacing standard neighborhoods of $S$, keeping
the contact structure fixed on exterior collars.

Near a twisting curve write $\eta=(dy+s\,dx)/\sqrt{1+s^2}$ with
$x$ along the curve and $s=\tan D(t-t_0)$. Cut at $s=0$ and glue
by $x\mapsto x+g(y)$, where $g$ changes by the required number
of periods. Add $s\rho(s)g'(y)\,dy$ to the numerator below the cut,
with $\rho$ increasing from zero to one in a strip of width $d$.
This matches the upper form. The contact coefficient
$1-s^2\rho'g'$ is positive for small $d$ since $\rho'=O(1/d)$,
and the restriction to each $t$-page remains closed. The change
takes place inside a standard neighborhood of the twisting curve.

At $p$ and in the translating charts at $X_j$ write $z=re^{i\phi}$.
With $m=D+1$ and $m=1$, respectively, we have
$\eta=\dP(r^m\cos w)$, where $w=Dt+m\phi$ and $\dP$ differentiates
in $r,\phi$ at fixed $t$. There is no extra term since
$u\cdot X'_j=0$. These are standard Legendrian neighborhoods,
as $Z+iY_1=e^{iD\vartheta}z$ gives $\ker(dZ+D Y_1\,d\vartheta)$,
with $\vartheta=t$ in the translating charts. Take $t$ as the new
meridional angle and $U=-\phi+nt$ along the binding. Use $n=0$
at $p$. At a moving disk, keeping $U$ fixed rotates $\phi$ through
$n$ turns, giving precisely the freedom to supply the remaining
boundary twist.

In three successive radial intervals near the core increase $f$
from $r^2$ to $1$, increase $H_0$ from zero to $r^m$ with $H_0'>0$
where positive, and decrease $\chi$ from one to zero. Set
\[
 \Lambda=f\,dt,\qquad A=\dP(H_0\cos w)+\eps\chi\Lambda,\qquad
 \alpha=A+\sigma\chi\beta,\qquad 0<\sigma\ll\eps\ll1 ,
\]
substituting $d\phi=-dU+n\,dt$ after differentiation. Extend
$\Lambda$ by $dt$ and $\alpha$ by the exterior form just described.
Before $\chi$ decreases, the contact volume of $A$ has coefficient
$DmH_0 H_0'$ in $(t,r,\phi)$. Where $\chi$ decreases it is positive by
openness. On $\{H_0=0\}$ the coefficient of $\sigma$ in the volume
of $\alpha$ is $\eps Q(\beta)>0$, where
$Q(\gamma)=\Lambda\wedge d\gamma+\gamma\wedge d\Lambda$.
Thus $\alpha$ is contact by compactness. It is positive on the
binding and $d\alpha$ is nonnegative on the pages since
$\beta(\partial_U)>0$ near the core and $\chi'\leq0$.

For $\gamma_s=(1-s)\alpha+s\beta$ the form $Q(\gamma_s)$ is
nonnegative, and positive for $s>0$. Hence
$\gamma_s+M s(1-s)\Lambda$ is contact for large $M$, by openness
at the endpoints and compactness in between. All these forms
annihilate $TK'$, so the Gray vector field is tangent to $K'$.
Indeed, for each form $\gamma$ on this path and each $T\in TK'$,
the Gray vector field $Z$ satisfies
$d\gamma(Z,T)=-\dot\gamma(T)=0$. The resulting contactomorphism,
composed with the identification given by $\beta$, takes $K'$ to $K$. Outside the replaced solid tori
$\alpha$ agrees with $\eta$, even on an inner collar. We thus obtain
a contactomorphism from the exterior of $S$ in $V$ to the complement
of the interiors of these solid tori in $Y$.

\filbreak
\medskip
\noindent\emph{Gluing back the solid tori.}
The solid tori we must glue to the exterior of $S$ are tight,
since their images in $Y$ miss $J$. Their meridians cannot be
contact longitudes, since a Legendrian longitude with the torus
framing would then bound an overtwisted disk. Matching meridians
give the original tight extension \cite[Proposition~3]{DG01}.
Otherwise use the Ding--Geiges algorithm to realize the prescribed
tight extension by contact $\pm1$-surgeries on successive push-offs
and stabilizations \cite[Lemmas~2.2, 2.3 and Remark~2.4(2)]{EKO23}.

Work in disjoint intervals about the pages containing the components
of $S$. Push-offs lie on nearby pages. Either Legendrian stabilization
is obtained by plumbing a positive Hopf band along a boundary-parallel
arc, approaching the binding from the chosen side of the knot
\cite{Ozb06,Ona10}, \cite[proof of Proposition~3.2]{Ste}.
Both sides reach the binding by Stokes' theorem. Since the band has
both ends on the same boundary component, the genus is unchanged.
These local moves leave $K'$ on a single page. Contact $\pm1$-surgery inserts a Dehn twist of the opposite
sign \cite[Theorem~5.7]{Etn06}. Transporting the resulting genus-one
open book to $Y$ puts $K$, and hence $L$, on one page. The framings
agree since the Reeb field of a compatible form is transverse to
both the contact planes and the page along the link.\hfill$\square$

\end{document}